\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[margin=1in,headheight=15pt]{geometry}
\usepackage{xcolor,fancyhdr}
\definecolor{ink}{HTML}{124D61}
\usepackage[colorlinks=true,allcolors=ink]{hyperref}
\hypersetup{pdftitle={Exact realization of compatible systems by abelian varieties},pdfauthor={Christopher D. Long}}
\newcommand{\Q}{\mathbb Q}\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}\newcommand{\R}{\mathbb R}
\newcommand{\qb}{\overline{\Q}}\newcommand{\End}{\operatorname{End}}
\newcommand{\Hom}{\operatorname{Hom}}\newcommand{\tr}{\operatorname{tr}}
\newcommand{\ind}{\operatorname{ind}}\newcommand{\Fr}{\operatorname{Fr}}
\newcommand{\lcm}{\operatorname{lcm}}
\newcommand{\et}{\mathrm{\acute et}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\setup}[1]{\par\medskip\noindent\textbf{#1.}\enspace}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\color{ink}\LARGE\bfseries Exact realization of compatible systems\\[4pt] by abelian varieties\par}
\medskip
Christopher D. Long\quad $\cdot$ \quad Preprint\quad $\cdot$ \quad 30 December 2026
\end{center}
\begin{abstract}
Suppose every absolute constituent of one member of a semisimple rational compatible system over a number field occurs in a Tate module over that field. If the system is defined at every prime, two copies always form the Tate modules of a single abelian variety. One copy suffices exactly when one member has a perfect alternating pairing with cyclotomic multiplier. We determine the primes at which rational companions exist and the exact multiplicity spectrum for systems with such a pairing. Omitting one prime gives a different spectrum from omitting two. The proofs use the single-prime multiplicity calculation of justin. We also give a weight-one application under two alternative constituent results from \texttt{constantterm/gln}.
\end{abstract}
\section{Exact realization}
Let $K$ be a number field, $G=G_K$ and $S$ a nonempty set of rational primes. Put $U_\ell(B)=T_\ell B\otimes_{\Z_\ell}\Q_\ell$ for an abelian variety over $K$. Use arithmetic Frobenius on these covariant modules.

We work with continuous semisimple $\Q_\ell$-representations $V_\ell$ of $G$ of common finite rank, for $\ell\in S$. We require only trace compatibility. There are $t_v\in\Q$ indexed by the finite places of $K$ such that, for each $\ell$, outside a finite set depending on $\ell$ the representation is unramified and $\tr V_\ell(\Fr_v)=t_v$.

\setup{Constituent hypothesis (C)}
For some $\ell_0\in S$ every absolutely irreducible constituent of $V_{\ell_0}\otimes\qb_{\ell_0}$ occurs in $U_{\ell_0}(B)\otimes\qb_{\ell_0}$ for some abelian variety $B/K$, allowed to vary with the constituent.

Call the system \emph{paired} if for some $s\in S$ there is a perfect alternating $G$-equivariant form $V_s\times V_s\to\Q_s(1)$. Write $k(V)$ for the least $k\ge1$ for which a single abelian variety $A/K$ satisfies $V_\ell^{\oplus k}\simeq U_\ell(A)$ for every $\ell\in S$.
\begin{theorem}\label{main}
Assume (C). If $S$ consists of all primes, $k(V)$ is one for a paired system and two otherwise. If some member is absolutely irreducible, $k(V)=1$ automatically. In each case the realizing variety is unique up to $K$-isogeny.
\end{theorem}
Exact realization means $k(V)=1$. It prescribes neither lattices nor a polarization inducing a specified form.
\clearpage
\section{Missing primes and earlier results}
Write $\mathcal P$ for the rational primes. For $k\ge1$ define
\[
 L(k)=\sum_{p^a\parallel k,\ a>0} p^a,\qquad
 C(k)=L(k)-\mathbf 1_{\{v_2(k)=1\}}.
\]
In particular $L(1)=C(1)=0$. The distinction between one and two omitted primes is visible even in rank two.

\begin{theorem}\label{spec}
Fix $S$ and $g\ge1$. As $K$ and the paired systems of rank $2g$ on $S$ satisfying (C) vary, the possible values of $k(V)$ are exactly
\[
\begin{array}{c|c}
|\mathcal P\setminus S| & \text{possible multiplicities}\\ \hline
0 & \{1\}\\
1 & \{k\ge1:L(k)\le g\}\\
\ge2 & \{k\ge1:C(k)\le g\}.
\end{array}
\]
All values are attained with integral common good Weil polynomials of weight one and de Rham representations of weights $0,-1$.
\end{theorem}
For example, in rank eight the three rows give respectively
\[
 \{1\},\qquad \{1,2,3,4\},\qquad \{1,2,3,4,6\}.
\]
The missing value $6$ in the middle row needs explanation. An index-two factor over $\Q$ can contribute at half-rank one when two places are available for ramification. With one omitted prime and an alternating pairing, reciprocity rules this out.

\setup{Relation to previous work}
For one prime, justin \cite[Lemmas 3--4 and Proposition 5]{J} proves the decomposition, descent of multiplicities and formula for $k$ that we use. Theorem 2 there gives the $C(k)$ spectrum when the prime can vary. Once a power is realized at one prime, its simultaneous realization at the other given primes follows directly by comparing traces. Neither the formula nor this transfer is our priority claim.

Our question is which primes can be added with the same traces over the rational local field itself. The finite-place condition is a divisibility test for a module over a division algebra. The real-place condition is detected by a pairing at any one prime. These tests give Theorem~\ref{main} and distinguish the middle row of Theorem~\ref{spec}.

Patrikis, Voloch and Zarhin \cite[Theorem 3.1]{PVZ} prove an all-prime result under standard conjectures and hypotheses including an absolutely irreducible member. Their \S4 gives obstructions when one prime is missing, including the type II fourfold used below. We assume (C) and allow reducible systems. Section~\ref{app} explains two ways to obtain (C) for abstract systems. Neither is used in the proofs of Theorems~\ref{main} and~\ref{spec}.
\clearpage
\section{Rational companions}
We may exclude the zero system, which is realized by the zero variety. Take pairwise nonisogenous $K$-simple varieties $B_i$ supplying exactly the simple isogeny factors needed at $\ell_0$. Put
\[
 D_i=\End^0_K(B_i),\qquad F_i=Z(D_i),\qquad
 d_i^2=[D_i:F_i],\qquad f_i=[F_i:\Q].
\]
For every rational prime $q$, Faltings's theorems \cite{F} give
\begin{equation}\label{dec}
 U_q(B_i)\otimes\qb_q
 =\bigoplus_{\tau:F_i\hookrightarrow\qb_q} W_{i,\tau,q}^{\oplus d_i}.
\end{equation}
Indeed the commutant becomes $\prod_\tau M_{d_i}(\qb_q)$, and the Hom spaces across different $i$ vanish. Thus the simple modules $W_{i,\tau,q}$ are pairwise distinct for fixed $q$. Their dimension is $s_i=h_i d_i$, where $h_i=\dim_{D_i} H_1(B_i(\C),\Q)$ for a chosen complex embedding. This follows by comparison on each central summand of the free $D_i$-module.

\setup{Reduction to a single prime}
By \cite[Lemma 4]{J} the multiplicity of $W_{i,\tau,\ell_0}$ in $V_{\ell_0}\otimes\qb_{\ell_0}$ is an integer $m_i>0$ independent of $\tau$. If the rank has not been assumed even, apply that lemma to two copies and cancel two in the multiplicities. Its hypotheses are exactly rational good traces and (C) at $\ell_0$, with even positive rank. For any positive common multiple $N$ of the $d_i$, put
\[
 B=\prod_i B_i^{Nm_i/d_i}.
\]
Equation~\eqref{dec} gives $U_{\ell_0}(B)\simeq V_{\ell_0}^{\oplus N}$ by equality of semisimple characters. Thus at each $q$ the representation
\[
                  X_q=\bigoplus_{i,\tau}W_{i,\tau,q}^{\oplus m_i}
\]
has good traces $t_v$ outside a finite set, by independence of $q$ for $B$. By Chebotarev and Brauer--Nesbitt, any semisimple rational $q$-adic companion with these traces becomes $X_q$ over $\qb_q$. This applies in particular to every given member. Conversely, any rational form of $X_q$ is continuous and finitely ramified, by checking its matrices after scalar extension. Semisimplicity survives scalar extension by separability of the finite-dimensional image algebra in characteristic zero.

By \cite[Proposition 5]{J}, or by comparing exponents in \eqref{dec},
\begin{equation}\label{min}
 k(V)=\lcm_i u_i,\qquad
 u_i=\frac{d_i}{\gcd(d_i,m_i)},\qquad
 \dim V_\ell=\sum_i f_i s_i m_i .
\end{equation}
Indeed for any admissible $k$ the exponents must be $km_i/d_i$ by Faltings, and when integral these give a product realizing the system at every given prime. Equality of characters over $\qb_q$ implies equality over $\Q_q$ and hence an isomorphism there by semisimplicity. Faltings gives uniqueness up to isogeny.
\clearpage
\begin{proposition}\label{local}
For a place $w$ of $F_i$ put $e_{i,w}=\ind(D_i\otimes_{F_i}F_{i,w})$. For any rational prime $q$ and $a\ge1$, there exists a continuous semisimple $\Q_q$-representation with good traces $a t_v$ outside a finite set if and only if
\[
                      e_{i,w}\mid a m_i\qquad(i,\ w\mid q).
\]
Here a companion is required to be unramified outside a finite set. In particular all but finitely many missing primes admit companions for $a=1$.
\end{proposition}
\begin{proof}
At $w\mid q$ write the local algebra as $M_{d_i/e}(\Delta)$ with $e=e_{i,w}$ and $\dim_{F_{i,w}}\Delta=e^2$. For a putative companion $Y$ the $w$-part of $\Hom_G(U_q(B_i),Y)$ has dimension $d_i a m_i$ over $F_{i,w}$, by extension along any embedding over $w$ and comparison with $X_q^{\oplus a}$. Formation of Hom commutes with scalar extension since a finite subsystem of the linear equations suffices. Precomposition gives a right module over the local algebra. Every simple right module has dimension $d_i e$, proving necessity.

Conversely, a primitive diagonal idempotent of the local matrix algebra acts on the $w$-part of $U_q(B_i)$. After splitting it has rank $e$ on the multiplicity space at each embedding above $w$, so its image supplies $e$ copies of each corresponding simple. Take $a m_i/e$ copies of that image and sum over $i,w\mid q$. This constructs a rational form of $X_q^{\oplus a}$, with the stated traces. Only finitely many local indices exceed one.
\end{proof}

\setup{An example of a missing companion}
Let $P$ be the quaternion group of order eight, $U$ its irreducible complex character of degree two and $\psi$ a faithful character of $C_7$. On $\Gamma=P\times C_7$ consider
\[
               \chi=U\otimes\sum_{a=1}^6\psi^a .
\]
This sum of a single Galois orbit gives a simple component of $\Q[\Gamma]$ isomorphic to $D\otimes_\Q\Q(\zeta_7)$ for $D=(-1,-1)_\Q$. Indeed $P$ generates the Hamilton component via the quaternion units, and the nontrivial cyclic characters form the cyclotomic component. There are two places over 2 of local degree three, since $2$ has order three modulo $7$. Both retain invariant $1/2$ by restriction, while all other places split. After splitting a simple module has multiplicity the division index at each embedding. Thus $\chi$ has a $\Q_q$-form $R_q$ precisely for $q\ne2$.

Choose a Galois extension $L/K$ of number fields with group $\Gamma$ and a non-CM elliptic curve $E/K$, as in Section~\ref{double}. The representations $V_q=U_q(E)\otimes R_q$ form a system satisfying (C) by the regular representation in the Tate module of $\operatorname{Res}_{L/K} E_L$. Semisimplicity and compatibility follow as in Section~\ref{double}. Distinct dual pairs in $\chi$ give a perfect symmetric form, by evaluation on the two summands of each pair. Existence descends to $\Q_q$ by the determinant argument of Lemma~\ref{sign}. The elliptic pairing therefore gives the required alternating form.

A rational companion at 2 would, after scalar extension, be the analogous tensor with the sum of the indicated absolute finite constituents. Indeed this tensor has the prescribed good traces and is semisimple. Applying $\Hom_{G_L}(U_2(E),-)$ before extending scalars would then give a $\Q_2$-form of $\chi$, since $\End_L^0(E)=\Q$ and Hom commutes with scalar extension. This contradicts the two local indices.
\clearpage
\section{The alternating form}
Choose a polarization on each $B_i$ over $K$. Its Rosati involution is positive on $D_i$, whether or not $B_i$ is geometrically simple. We use the Albert classification \cite[\S21]{Mu}. Types I, II and III have totally real center fixed pointwise. Type I is commutative, type II is totally indefinite quaternionic and type III is totally definite quaternionic. The last is exactly the case with real ramification. In type IV the center is CM and Rosati acts on it by complex conjugation.

\begin{lemma}\label{sign}
For every prime $q$ where $X_q$ has a $\Q_q$-form, that form admits a perfect alternating $G$-pairing to $\Q_q(1)$ if and only if $m_i$ is even for every type III factor.
\end{lemma}
\begin{proof}
Work first over $L=\qb_q$. In type IV, the polarization pairs the block for $\tau$ with that for $\bar\tau$ perfectly, since their central idempotents are adjoint. Their simple constituents are therefore twisted duals. They occur equally often in $X_q$, so evaluation and its negative transpose give the required form on their sum.

In the other types the summand $W\otimes L^{d_i}$ of \eqref{dec} for a fixed embedding is nondegenerate, since its central idempotent is self-adjoint. Here $W=W_{i,\tau,q}$.
By Schur's lemma $W\simeq W^\vee(1)$ and the polarization on this block is $b\otimes h$, where $b$ spans the line of pairings on $W$ and $h$ is a nonsingular form on $L^{d_i}$. Each factor has a symmetry sign and the signs are opposite. The adjoint of $h$ is the split Rosati involution on the matrix algebra.

In type I the multiplicity is one, so $h$ is symmetric. In type II the involution is orthogonal, hence $h$ is symmetric. In type III quaternion conjugation becomes
\[
 X\longmapsto \tr(X)I-X=J^{-1}X^tJ,\qquad
 J=\begin{pmatrix}0&1\\-1&0\end{pmatrix}.
\]
Thus $h$ is alternating, since forms with the same adjoint differ by a scalar. In particular $b$ is symmetric precisely in type III among these three types. Compare \cite[Theorems 7.2 and 7.5]{FFG} in the setting treated there.

No other simple can pair with this $W$. Consequently on $W\otimes L^{m_i}$ one needs a nonsingular alternating form on the multiplicity space in type III and a nonsingular symmetric form otherwise. This proves the criterion over $L$. The space of alternating equivariant forms is cut out by linear equations over $\Q_q$. If the parity condition holds, the determinant is nonzero somewhere over $L$, so it is a nonzero polynomial and is nonzero somewhere over the infinite field $\Q_q$. This argument also works at $q=2$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
Over number fields the index equals the period and is the least common multiple of all local indices \cite{R}. Thus
\begin{equation}\label{place}
 k(V)=\lcm_{i,w}\frac{e_{i,w}}{\gcd(e_{i,w},m_i)}.
\end{equation}
By Proposition~\ref{local} only omitted finite primes and real places can contribute. For a full system only type III with odd multiplicity contributes, giving two. Apply Lemma~\ref{sign}. If some member is absolutely irreducible, there is just one factor, $F_i=\Q$ and $m_i=1$. Every finite local invariant is zero, so the real invariant vanishes by reciprocity. This proves the remaining assertion.
\end{proof}

\setup{One missing place}
In a paired system the Brauer class $m_i[D_i]\in\operatorname{Br}(F_i)$ has zero invariants everywhere except possibly above omitted primes. In particular, if it has at most one possible exceptional place, it vanishes by reciprocity. This statement counts places of $F_i$. One omitted rational prime may lie below several of them. The distinction will account for the second row of Theorem~\ref{spec}.
\clearpage
\section{The multiplicity spectrum}
\begin{proof}[Upper bounds in Theorem~\ref{spec}]
The full case follows from Theorem~\ref{main}. With at least two missing primes the bound $C(k(V))\le g$ already follows by applying \cite[Theorem 2]{J} at $\ell_0$ and using \eqref{min}. Suppose just $p$ is missing. For every $u_i>1$, the preceding reciprocity argument forces at least two places of $F_i$ over $p$, hence $f_i\ge2$. As $d_i\mid s_i$,
\[
       L(u_i)\le u_i\le d_i\le s_i\le f_i s_i m_i/2 .
\]
The sum of the distinct exact prime powers of an integer is at most their product for an integer greater than one. Also $L$ is subadditive under least common multiples, by taking the larger power at each prime. Summing gives $L(k(V))\le g$ as claimed.
\end{proof}

\setup{Varieties with prescribed ramification}
For clarity we specify the ramification in the constructions of \cite[\S4]{PVZ} and \cite[Lemma 6]{J}. The following table gives absolutely simple varieties $B$ over number fields, after enlarging the field to define all endomorphisms. Here $D=\End^0(B)$ has index $d$ and center $F$. In the first two rows choose a quadratic field of the indicated sign in which the chosen omitted prime $p$ splits. In the last row $p,p'$ are distinct omitted primes.
\[
\begin{array}{c|c|c|c|c}
d&F& \text{nonzero invariants}& \dim B & (\dim U_q(B))/d\\ \hline
d\ge3&\text{imaginary quadratic}&1/d,-1/d\text{ above }p&d^2&2d\\
2&\text{real quadratic}&1/2,1/2\text{ above }p&4&4\\
2&\Q&1/2,1/2\text{ at }p,p'&2&2
\end{array}
\]
Such quadratic fields exist also for $p=2$, for instance by weak approximation on square classes. The invariant sequence gives the prescribed division algebras.

For the first row use the proof of \cite[Lemma 6]{J} with the chosen pair of places. The corestriction to $\Q$ vanishes since each sum over a rational place is zero. Hence there is an involution of the second kind \cite[Theorem 3.1(2)]{KMRT}. At infinity it is adjoint to a nonsingular Hermitian matrix $H$. Choose a rational fixed element $a$ sufficiently close to $H^{-1}$ in the real fixed space. Then $Ha$ is positive definite and $x\mapsto a^{-1}x^*a$ is positive. This uses density of the rational points of a vector space.

The weight-one classification \cite[Theorem 3.1]{T} with $m=1$, $q=d$ in its notation and signature $(1,d-1)$ gives the desired endomorphism algebra. Indeed the product of the two signature entries is positive and the low-degree exceptions do not apply. To see the signature concretely, identify the positive involution on $D_\R=M_d(\C)$ with conjugate transpose. Choose a rational $z$ satisfying $z^*=-z$ with eigenvalues $i\lambda_j$ of signs $(1,d-1)$ for the real numbers $\lambda_j$, by approximation. On the left module $D$ use
\[
             (x,y)\longmapsto\operatorname{Tr}_{F/\Q}
                 \operatorname{Trd}_{D/F}(x^*y z).
\]
This is alternating. In a unitary eigenbasis for $z$, right multiplication by $\operatorname{diag}(-i\operatorname{sgn}\lambda_j)$ is a compatible complex structure. Pairing a vector with its image gives twice the sum of squared column norms weighted by $|\lambda_j|$. Thus the required domain is nonempty, up to exchanging the two embeddings.
\clearpage
For the last two rows the algebra is of type II. Use $x\mapsto u\bar x u^{-1}$ with $u$ a pure quaternion of totally negative square and $\bar x$ the standard conjugate. Such a quaternion exists by approximation in the trace-zero space at the split real places. In real matrices it is conjugate at each place to a scalar multiple of $J$, giving transpose in a suitable basis. The type II case of \cite[Theorem 3.1]{T} with $m=1$ gives the dimensions in the table. The real quadratic case is the construction in \cite[\S4]{PVZ}. Using type II here avoids the exceptional balanced type IV case $m=1$, $q=2$ of \cite{T}.

In each row the weight-one Hodge structure gives a complex abelian variety, up to isogeny. One may use homology, or pass to the opposite algebra for cohomology, which reverses the listed invariants without changing their unordered pair. The specialization theorem \cite[Theorem 8.1, proof by Moonen]{HL} preserves the dimension and geometric endomorphism algebra with involution over a number field. The algebra being division implies geometric simplicity.

\begin{proof}[Attainment in Theorem~\ref{spec}]
For each $q\in S$ the algebra splits at every place over $q$. Take the sum of one primitive diagonal idempotent at each such place and let $Y_q$ be its image on $U_q(B)$. Then $Y_q^{\oplus d}\simeq U_q(B)$ over $\Q_q$. This is the construction of \cite[Lemma 7]{J} applied separately at every allowed prime. The center need not split over $\Q_q$.

The traces are those for $B$ divided by $d$. At any good place away from $q$ the monic characteristic polynomial of $Y_q$ is the unique monic $d$th root of the polynomial for $B$. Its coefficients are rational by successively comparing coefficients in characteristic zero, and integral by integrality of the roots. This proves compatibility. The de Rham properties pass to direct summands. Lemma~\ref{sign} gives a pairing since the types are IV and II. The single central orbit has $m=1$, hence $k(Y)=d$ by \eqref{min}.

For every exact prime power $d\parallel k$ take the first row for $d\ge3$. For $d=2$ take the second row with one omission and the last with at least two. Over a common number field these factors remain simple and mutually nonisogenous by their distinct dimensions. Their sum has half-rank $L(k)$ or $C(k)$ as appropriate and minimum multiplicity $k$. Fill any remaining half-rank with copies of an elliptic Tate module. For $k=1$ use only the elliptic curve. This proves all assertions.
\end{proof}
\setup{A check in rank eight}
To obtain six copies as the minimum, the last row and the degree-three instance of the first row use half-ranks one and three. If just $p$ is omitted, the second row instead costs two and the minimum half-rank rises to five.
\clearpage
\section{Sharpness of doubling with all primes present}\label{double}
Here is an example where every finite companion exists but a single copy fails. Let $P=Q_8$ be the quaternion group and $D_{10}$ the dihedral group of order ten. Choose $L/K$ with group $\Gamma=P\times D_{10}$ over some number field, for instance by embedding $\Gamma$ in a symmetric group, taking a symmetric Galois extension of $\Q$ and passing to the fixed field of $\Gamma$. Let $E/K$ be a non-CM elliptic curve, for instance one with nonintegral rational $j$.

Let $U$ be the faithful degree-two irreducible character of $P$ and $\rho_1,\rho_2$ the two degree-two irreducible characters of $D_{10}$. The sum
\[
                   \chi=U\otimes(\rho_1+\rho_2)
\]
is a single Galois orbit taken once. The rational simple component for $U$ is the Hamilton algebra $D=(-1,-1)_\Q$, by sending the quaternion generators to $i,j$. For the dihedral pair the component is $M_2(F)$ with $F=\Q(\sqrt5)$. Indeed the characters are conjugate with field $F$, and multiplication by $\zeta_5$ and complex conjugation on $F(\zeta_5)$ give a model over $F$. The component for $\chi$ is consequently $M_2(D\otimes_\Q F)$.

The Hamilton algebra ramifies precisely at $2$ and infinity. Since $2$ is inert in $F$, its invariant is multiplied by two there, while both real invariants remain $1/2$. Thus $\chi$ has a $\Q_q$-form $R_q$ at every finite prime, but no rational form. Indeed a simple module for a matrix algebra over a division algebra becomes a sum with multiplicity the division index at each embedding after splitting.

Put $V_q=U_q(E)\otimes R_q$, with $R_q$ inflated to $G$. This rank-16 system is semisimple by restriction to $G_L$ and averaging a splitting over $\Gamma$. Its good Frobenius polynomials are integral, independent of $q$ and of weight one, by the rational finite character and the elliptic roots. It satisfies (C) by the regular representation in the Tate module of $\operatorname{Res}_{L/K} E_L$.

If an abelian variety $A/K$ realized one member, the rational $\Gamma$-module $\Hom_L(E_L,A_L)\otimes\Q$ would afford $\chi$. Indeed Faltings over $L$ identifies its $q$-adic realization equivariantly with
\[
            \Hom_{G_L}(U_q(E),V_q)\simeq R_q,
\]
since $\End_L^0(E)=\Q$. This contradicts the real invariants. Hence $k(V)=2$ by Theorem~\ref{main}. Independently, each of the two finite constituents is symplectic. Tensoring with the elliptic representation gives distinct twisted orthogonal simples, each occurring once. Simplicity and distinctness follow by the same $G_L$-Hom calculation and semisimplicity. Thus the required alternating pairing cannot exist.
\clearpage
\section{Weight-one systems}\label{app}
For the application we use the following alternatives from the weight-zero-or-one theorem of \cite{GLN}, in their classical interpretation. We specify the input to distinguish it from the local and global descent proved above.

\begin{corollary}\label{appcor}
Assume the relevant constituent assertion of \cite{GLN}. Let $(H_\ell)$ be a continuous semisimple rational compatible system over $K$ at every prime, unramified away from finitely many places for each member. Assume the common monic good Frobenius polynomials, taken at geometric Frobenius, are pure of weight one. Suppose either
\begin{enumerate}
\item one member is de Rham at every place above its coefficient prime and all its labelled Hodge--Tate weights belong to $\{0,1\}$, with $\Q_\ell(1)$ of weight $-1$, or
\item the common polynomials lie in $\Z[T]$ outside a finite set.
\end{enumerate}
Then $H_\ell\simeq H^1_{\et}(A_{\bar K},\Q_\ell)$ for a single $A/K$ at all primes if and only if one $H_s$ has a perfect alternating $G$-pairing into $\Q_s(-1)$. Without such a pairing two copies are necessary and sufficient.
\end{corollary}
\begin{proof}
Set $V_\ell=H_\ell^\vee$. Duality and reversal of Frobenius cancel in the characteristic polynomial, and the pairing condition becomes the one in Theorem~\ref{main}.

In case 1 use the last clause of the theorem in \cite{GLN}, named \texttt{FontaineMazurWeightsZeroOne}. Each absolute irreducible summand $R$ of the indicated $H_\ell$ is defined over a finite extension of $\Q_\ell$ by choosing a basis of its subspace. It inherits finite ramification, the de Rham property and the weight bounds. The clause gives finite image for $R$, finite image for $R(1)$, or realization of $R$ as the dual of an absolute Tate-module constituent over $K$. In the first two cases geometric Frobenius eigenvalues on $R$ have absolute value $1$ or $Nv$, respectively, contradicting purity. Hence (C) holds.

In case 2 use the forward implication in \texttt{GaloisForm.sum} in the first clause of the same theorem. For $V_\ell\otimes\qb_\ell$ the predicate \texttt{WeilOfWeightOne} holds with coefficient field $\Q$ by integrality and purity. Its conclusion decomposes this representation as a sum of absolute Tate-module constituents, again giving (C). Theorem~\ref{main} finishes both cases.
\end{proof}

\setup{Scope}
Only this corollary uses \cite{GLN}. In particular, case 2 characterizes first cohomology among systems with integral good polynomials of weight one, without initially requiring a labelled de Rham condition. No assertion about algebraic correspondences realizing a prescribed map into higher cohomology is needed or obtained.
\clearpage
\section*{Source and verification notes}
The notation in \cite{J} uses $E_i$ for the center, $e_i$ for its degree, and $k_{\min}$ for the minimum in \eqref{min}. The local splitting argument in Lemma 9 of \cite{J} allows a coefficient extension. Proposition~\ref{local} tests existence over $\Q_q$ itself. Hypothesis W there enters an application to algorithmic Shafarevich. Our proofs of the two main theorems use the results of its earlier sections only.

In the pinned source \cite{GLN} the theorem is
\begin{center}
\texttt{Results.weights\_zero\_one\_iff\_abelian\_varieties}
\end{center}
(lines 37686--37690). For the two alternatives see lines 29367--29370 and 19287--19301, 19341 respectively. The definition of \texttt{Constituent} at lines 19179--19183 embeds a positive number of copies in a Tate module. This suffices for (C).

The optional file \texttt{anc/checks.py} checks the arithmetic of \eqref{place}, the finite character calculations and small instances of the spectra. No computational result is used as a proof.

\begingroup\small\raggedright

\endgroup
\end{document}